\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{What repeated pretty good measurements forget}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperEmail}{kt4454@cs.princeton.edu}
\newcommand{\PaperDate}{2 January 2027}

\usepackage{amsmath,amssymb}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\CorrespondingAuthor}{\href{mailto:\PaperEmail}{\PaperAuthor}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}

\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\CorrespondingAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\CorrespondingAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  What does a measurement lose by returning only a candidate state?
At fixed accuracy, predicting $m$ bounded observables with failure
probability $\delta$ costs order $\log^2(2m/\delta)$ copies in the
worst case for repeated pretty good measurements using the original
prior. Even for one observable, reweighting the prior can save a
logarithmic factor. Our lower bound uses commuting observables,
for which a direct measurement needs only $O(\log(2m/\delta))$
copies.

At constant confidence we determine how much advice can replace
measurement. With $h$ mistakes allowed and $K$ bits from an adviser
who knows the input, the cost is of order
$\log^2(2m/(h+K+1))$ for $h+K\le m/16$.
Charging only for information about the input gives the same order.

A random linear system activates a chain of states at the chosen
batch size. We show that both ends of the chain can yield exactly
the same guess, even if the decoder changes the batch size and
rotation after every answer. We allow every real rotation.
The proof isolates one singular value while permitting arbitrary
collisions elsewhere.

\end{abstract}

\section{Can a decoder rescue a bad guess?}
Suppose two states give opposite answers to a question. A batch of
copies can still produce the same guess for both states. How much
of this ambiguity survives if the decoder chooses each new batch?

\[
\begin{array}{rclcl}
 \text{positive sign} & \searrow & & & \\
 & & \textcolor{accent}{\text{common label law}} & \longrightarrow &
 \text{no sign information}\\
 \text{negative sign} & \nearrow & & &
\end{array}
\]
For $1\le n\le b^2$ copies we force a common component of mass at least
$e^{-Cn/b}$, where $b$ sets the difficulty of the instance.
Multiplying these masses costs only the total number of copies.
The decoder cannot avoid that cost by changing the batch sizes.

A measurement of many copies of an unknown state can return a single guess of its identity. Can a better decoder turn a sequence of these guesses into accurate predictions of many observables? Even when the observables commute, the choice of what to record matters.

\begin{statementblock}{Theorem}{labels}{The cost of keeping only labels}

Fix \(0<\lambda<1\). For every sufficiently large \(m\) there is a known finite prior on states and a list of \(m\) commuting norm-one observables with the following property. To predict their means to additive error \(1/4\), allowing up to \(\lfloor m^\lambda\rfloor\) exceptions, with prior-average success \(2/3\) requires \(\Omega_\lambda(\log^2 m)\) copies in the model below. Measuring the common eigenbasis instead takes \(O(\log m)\) copies.

\begin{itemize}
\tightlist
\item
  On each fresh batch use the original prior and return the full label of a rotated pretty good measurement (PGM). Choose batch sizes and rotations adaptively. Allow any real rotation \(s\), the ordinary PGM, or the integral PGM with its random angle revealed.
\item
  Allow arbitrary decoding and up to \(\lfloor m^\lambda\rfloor\) extra classical bits in total, even from an adviser who knows the answer. Count the entire advice transcript, including timing, in this budget. The adviser may depend on past outcomes and the input but has no access to future measurement outcomes. No extra quantum operations are allowed.
\end{itemize}

\end{statementblock}

The common-basis bound follows from Hoeffding and a union bound. Only the observables commute. For commuting states the ordinary PGM can be simulated by posterior sampling from a common basis readout. Our construction uses noncommuting states.

The hidden sign can be read perfectly by a direct measurement. A small batch instead tends to report an uninformative background label. On larger batches a random linear system activates a chain of states joining both signs to one common label. The chain gets longer with the batch size. Its length controls how often the signs can still be confused.

\subsection{The role of the original prior}
Grewal, Pelecanos, Spilecki, Tang and Wright~\cite{gpstw}
give a fixed-prior average-case procedure using $O(\log^2(2m))$
copies at fixed accuracy and confidence (Section 4, Lemma 4.3).
Their Theorem 4.2 uses reweighting in Appendix A for high confidence.
Their discussion of a slowly decaying error probability for one
observable motivates a different question. Could several imperfect
guesses together reveal the correct answers, even if a median fails?
A tail estimate alone cannot answer it. We bound the probability of
success for the best joint decoder. The prior used in the measurement
is essential. Posterior refocusing~\cite{ghl} changes the experiment.

For one question, seeing the same ambiguous answer with probability
bounded below by $e^{-Cn/b}$ on a batch of size $n$ forces an error
of order at least $e^{-CB/b}$ on a total budget $B$, conditional
on an endpoint. Paying $e^{-O(b)}$ in prior mass and choosing
$b$ of order $\sqrt B$ gives precisely the confidence scale.
Sections~\ref{sec:1}--\ref{sec:3} construct such an experiment.

Section~\ref{sec:4} uses classical tools. Common mass gives an
erasure simulation~\cite{makur}. For adaptive direct products compare
Drucker~\cite[Lemma 6.1]{drucker}, and for changes of measure in
adaptive experiments see Kaufmann, Capp\'e and Garivier~\cite[Lemma 1]{kcg}.
The issue here is to force common mass in one finite quantum ensemble
for every batch size the observer can afford.

\section{Measurements in a classical block}\label{sec:1}

With \(S=\sum p_x\rho_x^{\otimes n}\), a rotated PGM has effects \(S^{-1/2+is}p_y\rho_y^{\otimes n}S^{-1/2-is}\) on its support. The ordinary measurement uses \(s=0\). The integral PGM of \href{https://arxiv.org/html/2610.06781v1}{Grewal et al., Definition 3.1} is a mixture with density \(\pi/(2\cosh^2(\pi s))\). Indeed its multiplier on a matrix entry in the eigenbasis of \(S\) is \((\log a-\log b)/(a-b)\) for two eigenvalues \(a,b>0\), with the continuous diagonal value. This is the rotated multiplier averaged by the displayed density, using its Fourier transform \(u/(2\sinh(u/2))\) (substitute \(v=e^{2\pi s}\) and integrate \(v^{iu/(2\pi)}/(1+v)^2\) by the beta integral). See also \href{https://arxiv.org/html/2608.06345v3}{Granha Jeronimo, Huang and Liu, (5) and Algorithm 2.4} with the change of variables \(u=-2s\). A zero-copy draw from the prior is free randomization. Their Algorithm 2.2 changes the prior.

Given the rotation, a product prior on product states gives independent answers across factors. Within a classical block of the input use the posterior weights conditional on that block, since the common block probability cancels in the measurement. We may use unnormalized weights throughout, since scaling \(S\) only adds a common phase to the normalized measurement amplitudes.

\subsection{A finite experiment for one sign}\label{a-finite-experiment-for-one-sign}

Let \(b\) be a large even integer. We construct one finite ensemble containing two orthogonal endpoint states with equal prior mass at least \(e^{-C_* b}\) each. They give opposite answers \(1,-1\) to one norm-one observable. Write \(P_+,P_-\) for the label laws on these inputs. For every integer \(1\le n\le b^2\) and every \(s\in\mathbb R\) we will have

\[               \sum_y\min(P_+(y),P_-(y))\ge e^{-C n/b}.          \tag{1}\]

All constants here are absolute. A polynomial lower bound in \(n\) at \(n\) of order \(b\) would lose a logarithm in the final exponent.

The quantum register has orthonormal vectors \(+,-\) and a private vector \(z_d\) for each integer \(b/2\le d\le b^2\). The endpoint states use the corresponding basis vectors. The observable is the difference of their projectors. A background state of weight one is the equal incoherent mixture of the endpoints. In addition there is a group of labels for each \(d\), supported on the two planes joining \(+\) or \(-\) to \(z_d\). We specify their weights below.

\subsection{Which group is active?}\label{which-group-is-active}

Each copy also carries a classical record. In the endpoint and background states this is an independent uniform pair \((u_d,v_d)\in\mathbb F_2^d\times\mathbb F_2\) for every \(d\). For a label in group \(d\), draw a \textbf{label parameter} \(a\) uniformly in \(\mathbb F_2^d\) as part of its prior. On each copy replace just \(v_d\) by \(a\cdot u_d\). Thus \(a\) persists across copies and the \(u_d\) are fresh. Only the first bit \(a_1\) affects the quantum vector.

On either endpoint input condition on the following event for a batch of size \(n\).

\begin{itemize}
\tightlist
\item
  For \(d<n\) the \(n\) equations in \(a\) are inconsistent.
\item
  For \(d=n\), if present, the rows are independent.
\item
  For \(d>n\) the rows together with the first coordinate vector are independent.
\end{itemize}

This event has probability bounded below by an absolute constant. For \(d<n\) the probability of consistency is at most \(2^{d-n}\). For \(d=n\) the probability of invertibility is \(\prod_{i=1}^n(1-2^{-i})\). For \(d>n\) the success probability is \(\prod_{i=0}^{n-1}(1-2^{i+1-d})\). Multiply over independent records, using \(\sum_{j\ge1}j2^{-j}<\infty\) for positivity. For \(n<b/2\) the negative log probability is \(O(2^{n-b/2})\).

Relative to the endpoint likelihood, each surviving group keeps exactly its original total weight, since a rank-\(n\) system has \(2^{d-n}\) solutions with individual likelihood ratio \(2^n\). At \(d=n\) exactly one parameter survives. At \(d>n\) the first bit is still fair. We will make a fair first bit destroy all off-diagonal entries in that group\textquotesingle s contribution to \(S\).

\section{A chain for each batch size}\label{sec:2}

Put \(R=100\), \(\beta=1/8\), \(x_d=1+d/b\) and

\[ L_d=\lceil A x_d^{3/5}\rceil,\qquad
 W_d=2^{-b/2}\exp\left(-\int_{b/2}^d (1+y/b)^{-6/5}\,dy\right).\]

Take \(A\) a sufficiently large absolute constant, fixed after the uniform estimates below. Give each endpoint weight \(W_\infty\) by the same integral. It is at least \(e^{-O(b)}\). For group \(d\) abbreviate \(L=L_d\). Round \(d\sin^2(\pi j/(2L))\) to the nearest integer \(k_j\) for \(0\le j\le L\). The spacing scale \(d/L^2\) is at least \(c b^{4/5}\) throughout. Use the following labels, with the indicated weights before the uniform split over \(a\).

\begin{itemize}
\tightlist
\item
  Give \(z_d\) weight \(\theta_d W_d R^{-L}\), where \(1\le\theta_d\le2\) will be chosen to isolate one eigenvalue.
\item
  For each endpoint \(e\) and \(0\le j<L\) let \(u=k_j\), \(v=k_{j+1}\), \(g=v-u\). Choose \(p\) so that the binomial masses \(B(k)\) at parameters \(d,p\) satisfy \(B(v)/B(u)=1/R\). This determines the odds uniquely. Give this link total weight \(W_d R^{-j}/B(u)\). Its vector is \(\sqrt{1-p}\,e+e^{i\phi}\sqrt p\, z_d\). Given \(a\), distribute the weight over phases \(\phi=2\pi l/(4b^2+1)\), \(0\le l<4b^2+1\), proportionally to \(1+2\beta(-1)^{a_1}\cos(g\phi)\).
\end{itemize}

Use normalized symmetric words indexed by the number of \(z_d\) letters in the plane, so the coefficient of word \(k\) on \(n\) copies has phase \(e^{ik\phi}\) and squared magnitude the binomial mass for \(n,p\). Phase averaging leaves only the diagonal and entries at separation \(g\), the latter multiplied by \(\beta(-1)^{a_1}\). The phase grid prevents aliasing. Averaging over a fair first bit removes those entries too.

\subsection{Three estimates on the chain}\label{three-estimates-on-the-chain}

Write \(H=d/L^2\). For a link \([u,v]\) the sine subtraction formula gives

\[       g\asymp H\min(j+1,L-j),\quad
       \min(v,d-u)\asymp H\min(j+1,L-j)^2 .\]

In particular adjacent gaps are comparable. Rounding affects only absolute constants.

First, \(B(u),B(v)\ge e^{-O(b)}\). At parameter \(p_0=(u+v)/(2d)\) both are at least \((d+1)^{-1}\exp[-O(g^2/\min(v,d-u))]\). Indeed start at parameter \(k/d\), where \(k\) is a mode, and change to \(p_0\). The negative log ratio is \(d\) times binary relative entropy, bounded by \(d(k/d-p_0)^2/[p_0(1-p_0)]\) by \(\log x\le x-1\). Between \(p_0\) and the desired parameter the mass at \(v\) only increases if moving right up to \(v/d\), and that at \(u\) only increases if moving left down to \(u/d\). The desired parameter lies between these endpoints for large \(b\), as also follows from the next estimate. Hence the smaller mass loses at most a factor \(R\) relative to the smaller initial mass. Since \(H=O(b)\), the polynomial number of total link weights sums to at most \(e^{O(b)}\). This proves the claimed normalized endpoint mass.

Second, outside \([u,v]\) at distance at least a fixed positive multiple of \(g\) the masses are at most \(B(u)e^{-\Omega(H)}\). Consecutive differences of \(\log B(k)\) decrease by at least \(c/\min(v,d-u)\) on the interval, by the ratio \(B(k+1)/B(k)=(d-k)p/((k+1)(1-p))\). Their average is \(-(\log R)/g\). Thus the first difference is at least \(c' H/g\) and the last at most \(-c'H/g\) for large \(b\). This puts the mode strictly inside and the parameter between \(u/d\) and \(v/d\). Continuing the slopes outward proves the estimate.

Third, any link\textquotesingle s contribution at its endpoint on \(n\le d\) copies is at most

\[ W_d R^{-j}\frac{(1-p)^n}{B(u)}
          \le W_d R^{-j}\exp(C(d-n)/L_d^2).\]

Indeed the ratio is at most one at \(n=d\), and at most \(e^{CH}\) at zero by the first estimate, absorbing \(\log(d+1)\) into \(H\). Interpolate its logarithm. All spacing and binomial constants can be taken independent of \(A\) for sufficiently large \(b\). Choose \(A^2\ge 4C\). Summing over links and over \(d>n\ge b/2\) gives at most \(C' W_n x_n^{6/5}\) since the exponent in the ratio to \(W_n\) is at most \(-3(d-n)x_d^{-6/5}/4\). Sum geometrically up to \(2n\) and bound the rest by \(O(b^2\exp(-c b^{4/5}))\). For \(n<b/2\) the same sum starting at \(d=b/2\) is at most \(C'2^{-b/2}\exp((b/2-n)/4)\) by comparison at \(b/2\).

\section{Why both endpoints give the same label}\label{sec:3}

Always work on the classical event above, in weights relative to the endpoint likelihood. For \(n<b/2\) both endpoints are eigenvectors of \(S\) with the same eigenvalue. The combined background label therefore has probability at least \(1/(1+C e^{-c(b/2-n)})\) on either input by the third estimate and its own contribution \(2^{-n}\). Together with the event probability this is at least \(e^{-C'n/b}\), since for \(n<b/4\) the loss is exponentially small and otherwise \(n/b\ge1/4\).

Suppose \(n\ge b/2\). Scale all weights by \(1/W_n\). The background endpoint contribution is bounded by one for large \(b\) since \((1+1/2)^{-6/5}<\log 2\). Each endpoint\textquotesingle s own weight is also at most one. The groups with \(d>n\) are diagonal in their separate planes and contribute at most \(C x_n^{6/5}\) at either endpoint. They have no other support on the two active planes. Put \(L=L_n\).

\subsection{Isolating just one mode}\label{isolating-just-one-mode}

The polar factor is discontinuous at zero. In particular the polar factor of a positive scalar \(t\) stays at one as \(t\) tends to zero. We compare spectral projections on selected intervals away from zero. Only one interval must contain a single eigenvalue.

Write \(S=TT^*\) with a column for each weighted pure vector, including its square-root weight. Mixed terms can be split into columns. We can restrict to the span of the two active planes of symmetric words, invariant under \(S\) and of dimension \(2n+1\). Restrict \(T\) to those rows. Let \(z\) denote the common central word and \(w=\theta_n R^{-L}\) its own label weight. The amplitude for that label on endpoint input \(e\) is, up to conjugation,

\[             \sqrt w\,\langle e,S^{-1/2}h(S)z\rangle ,
             \quad h(t)=t^{is}.\]

Inverses vanish on the kernel. The proof works for any function of modulus one on the positive spectrum. In particular a scalar rescaling can be absorbed into \(h\).

In each active link delete from its columns all chain coordinates \(k_i\) except its two designated ends. Also delete \(u-g,v+g\) when in range. These coordinates are outside the link by at least a constant multiple of \(g\). The second binomial estimate shows that the change from \(T\) to the resulting \(T_0\) has Frobenius norm \(\xi\le e^{-\Omega(b^{4/5})}\), after summing over phases and links. We do not assert that \(TT^*\) is close in absolute norm to \(T_0T_0^*\).

\subsection{One small eigenvalue prevents destructive interference}\label{one-small-eigenvalue-prevents-destructive-interference}

The chain coordinates now form an invariant subspace. Indeed a phase average couples only entries \(g\) apart, and the two possible outward neighbors were removed. Each arm has diagonal contributions \(R^{-j}\) and \(R^{-j-1}\) from link \(j\), with coupling of magnitude \(\beta R^{-j-1/2}\). Adjust signs along both arms. By symmetry the common central coordinate sees only the equal superpositions of the corresponding arm coordinates. On this subspace the matrix is tridiagonal of size \(L+1\), with diagonal

\[   D_0\in[1,C x_n^{6/5}],\quad D_j=2R^{-j}\ (0<j<L),\qquad
   D_L=(2+\theta_n)R^{-L}.\]

The center includes its own label of weight \(\theta_n R^{-L}\). The last coupling alone gains a factor \(\sqrt2\). Write \(b_j\) for the resulting positive couplings and \(J\) for the matrix. Since the off-diagonals normalized by the geometric means of adjacent diagonals are at most \(\beta\), its decreasing eigenvalues satisfy \(3D_i/4\le\lambda_i\le5D_i/4\) by the quadratic form bound and min-max. In particular \(\lambda_{i+1}/\lambda_i\le1/16\).

For \(f(x)=x^{-1/2}h(x)\) the end-to-end entry of \(f(J)\) equals

\[          \left(\prod_{j<L} b_j\right)
          \sum_{i=0}^L\frac{f(\lambda_i)}
                            {\prod_{j\ne i}(\lambda_i-\lambda_j)} .\]

Interpolate at the eigenvalues. Only the leading coefficient contributes since a path between the ends needs \(L\) steps. The term \(i=L\) dominates uniformly in \(s\). Relative to that term the absolute value at \(i<L\) is at most

\[ \left(\prod_{a\ge1}(1-16^{-a})^{-2}\right)
                16^{-(L-i)/2}.\]

Indeed bound each denominator difference by its larger entry times one minus the corresponding geometric ratio. The product of the larger entries is at least \(\prod_{j<L}\lambda_j\). The displayed bounds sum to less than one half, using \(\prod_{a\ge1}(1-16^{-a})\ge14/15\).

Multiplying by the label amplitude \(\sqrt w\) and the input projection \(1/\sqrt2\) therefore gives magnitude at least

\[       c\frac{\prod_{j<L} b_j}{\prod_{j<L}\lambda_j}
           \ge e^{-O(L)} .\]

Here the ratio of the powers of \(R\) is \(R^{-L/2}\) and the extra factor \(D_0\) is polynomial in \(L\). This is the estimate for the modified columns.

\subsection{Transferring the estimate without a rotation cutoff}\label{transferring-the-estimate-without-a-rotation-cutoff}

Choose \(\theta_n\in[1,2]\) to separate the lowest chain eigenvalue from the rest of the spectrum of \(T_0T_0^*\). The complementary block is independent of this parameter. All active links have the same sign choice. There are at most two choices, and the diagonal contributions from larger groups are fixed on the classical event. No other \(\theta_d\) enters these active planes.

As \(\theta_n\) increases from one to two, \(\lambda_L\) increases by at least \(R^{-L}/2\). Indeed its unit eigenvector has squared last coordinate at least \(1/2\). Its quadratic form is at least \(3/4\) times its diagonal form, all other diagonal entries are at least \(100R^{-L}\), and \(\lambda_L\le4R^{-L}\). Apply the minimum principle to that eigenvector at the larger parameter. The chain spectrum is independent of the sign after rephasing. By continuity we can avoid intervals of radius \(cR^{-L}/(n+1)\) around all \(O(n)\) complementary eigenvalues for both signs, for a small absolute \(c\). Make this choice separately for every \(n\) in advance.

Write \(\sigma_i=\sqrt{\lambda_i}\) and take disjoint intervals of radius \(\rho=c'R^{-L}/(n+1)\) about the \(\sigma_i\). Take \(c'\) small so the last interval has distance at least \(2\rho\) from all other unperturbed singular values, by factoring the difference of squares for nearby values. Require \(\rho\le\sigma_L/100\). Let \(P_i\) project onto the left singular vectors of \(T\) in interval \(i\). The last projection has rank one by the singular value perturbation bound, since \(\xi\ll\rho\).

For every unit chain eigenvector \(q_i\),

\[                  \|(I-P_i)q_i\|\le \sqrt 2\,\xi/\rho .\]

Indeed the Hermitian matrix with off-diagonal blocks \(T_0,T_0^*\) and zero diagonal has unit eigenvector \((q_i,T_0^*q_i/\sigma_i)/\sqrt2\) at \(\sigma_i\). Replacing \(T_0\) by \(T\) gives residual at most \(\xi\). Expand in the new eigenbasis and take the left component. This does not require a lower bound on all singular values.

Both \(TT^*\) and \(T_0T_0^*\) commute with reflection exchanging the arms. Only the symmetric input \(a\) (the normalized sum of the endpoints) contributes, with factor \(1/\sqrt2\). Both \(a,z\) lie in the symmetric chain. For \(x=a,z\) we therefore have

\[ \big|\|P_i x\|-|\langle q_i,x\rangle|\big|
 \le E,\quad \|(I-\textstyle\sum_i P_i)x\|\le E,\qquad
 E=2(L+1)\xi/\rho .\]

Expand \(x\) in the \(q_i\) and use disjointness. On interval \(i\) the contribution before the input factor is at most

\[ \frac{\sqrt w}{\sigma_i-\rho}\|P_i a\|\|P_i z\| .\]

On the last interval we also have the corresponding lower bound with \(\sigma_L+\rho\), because its projection has rank one. The omitted spectrum contributes at most \(E\), since \(wzz^*\le S\) implies \(\sqrt w\|S^{-1/2}z\|\le1\). Each unperturbed absolute term is \(\sqrt w|\langle a,q_i\rangle\langle q_i,z\rangle|/\sigma_i\). Thus the bounds change these terms by factors between \(0.98\) and \(1.02\) and additive errors \(O(E)\), since \(\sqrt w/\sigma_i=O(1)\). The total additive error is \(e^{-\Omega(b^{4/5})}\), negligible compared to \(e^{-O(L)}\). The last term still beats the sum of all other terms. Squaring and paying the constant classical event probability proves (1), since \(L=O(n/b)\) in this range. The label can depend on the classical block. Summing common submeasures over blocks preserves their total mass.

\section{How much side information would rescue the decoder?}\label{sec:4}

Take \(N=m\) independent factors, one observable per factor. Set \(b\) to the least even integer above \(\eta\log m\), with \(\eta>0\) small depending on \(\lambda\). The input \(X\) has the product prior. Give each factor a separate budget \(B=\lfloor\gamma b^2\rfloor\) for a fixed \(0<\gamma<1\). Allow arbitrary interleaving, with separate batch sizes and angles for different factors. Each request acts on fresh systems of one factor and uses its original marginal prior. Allow any spectral phase \(h\) of modulus one in place of \(t^{is}\) in each factor separately. Public randomness can supply any shared angles, including integral measurements. A full batch at a given rotation factors into the same request on each factor. Arbitrary joint phases need not factor and are not claimed.

Allow a finite sequence of classical messages \(A_t\) depending on \(X\) and the history \(H_t\) before message \(t\), including all public coins. A message can also disclose information about a past outcome. Future measurements still have the fresh law given \(X\) and the past. Include silences and timing in the messages. We allow

\[                K=\sum_t I(X;A_t\mid H_t)\le m^\lambda\]

in bits. This covers the stated advice since the conditional entropies sum to at most the entropy of the complete advice string. Independent coins may be public. Take all other decisions to be functions of the history. The success probability tends to zero.

\subsection{Replace every experiment by erasure coins}\label{replace-every-experiment-by-erasure-coins}

First suppress informative messages. For every request of size \(n\), the two endpoint laws have common mass at least \(e^{-C n/b}\) by (1). This holds conditional on every choice of public coins.

Give each factor \(B\) independent coins with erasure probability \(e^{-C/b}\). For a request of size \(n\) spend the next \(n\) coins. If all erase, draw from a common submeasure of mass \(e^{-Cn/b}\) normalized to probability one. Such a submeasure is obtained by scaling the pointwise minimum of the densities. Otherwise reveal the sign and sample the corresponding residual law. This simulates the experiment exactly, for every adaptive choice of sizes.

Give the decoder all nonendpoint inputs and all endpoint locations. Reveal all coins and every sign on a factor with even one nonerasing coin. All requests can now be simulated. Each factor independently hides a fair sign with probability \(w\ge2e^{-C_*b}e^{-CB/b}\). Conditional on the revealed data, each guess at a hidden sign is wrong with probability \(1/2\), independently, even if the guesses are correlated. Indeed fix the simulator and decoder coins first. Since distinct factors use distinct observables, the number of inaccurate answers dominates a binomial variable with parameters \(N,w/2\).

Choose \(\lambda<\nu<1\). For sufficiently small \(\eta\) we have \(Nw/2\ge m^\nu\) since \(\eta(C_*+C\gamma)<1-\nu\). In particular \(m^\lambda<Nw/4\). By the binomial lower tail bound, even with the permitted mistakes success has probability at most \(\exp(-m^\nu/8)\).

\subsection{Charge only for information that actually arrives}\label{charge-only-for-information-that-actually-arrives}

Let \(P\) be the true law of the input and full transcript. Define \(Q\) by replacing the adviser at each step with a draw from the actual conditional marginal \(P(A_t\mid H_t)\), using arbitrary defaults off its support. This is a randomized strategy with no informative advice. Use the same protocol and physical measurements. Keep all budgets enforced on every history by stopping at any invalid request. By the chain rule, only message kernels contribute to relative entropy, so \(D_{\rm KL}(P\Vert Q)=K\) in bits.

For the event \(E\) of success the simulation gives \(Q(E)\le\exp(-m^\nu/8)\). Coarsening to this event costs at most one bit of binary entropy in the inequality

\[ K\ge P(E)\log_2(1/Q(E))-1 .\]

Thus \(P(E)=o(1)\). This proves the theorem. Even a list of \(2^{\lfloor m^\lambda\rfloor}\) candidate answer vectors would not help. An adviser knowing the input could select a successful vector at the end if one exists. Doubling the information allowance leaves the bound unchanged.

\section{Confidence, even for one question}\label{sec:5}

\begin{statementblock}{Theorem}{confidence}{The cost of high confidence}

Fix any accuracy strictly between zero and one. With no advice and all answers required, the worst-case copy order for the original-prior model is

\[                      \Theta(\log^2(2m/\delta))\]

for \(m\ge1\) and \(0<\delta\le1/3\). The lower bound holds for commuting questions. At any fixed \(m\) this separates original-prior repetition from the reweighting algorithm of Grewal and coauthors.

\end{statementblock}

For the upper bound use \href{https://arxiv.org/html/2610.06781v1}{Grewal et al., Lemma 4.3 and the proof following it}. Rescale contractions to effects. At fixed accuracy a random-prefix integral PGM using \(O(\log(2m/\delta))\) copies has conditional error at most \(1/8\) on every question outside a set of prior mass at most \(\delta/2\), by the lemma and a union bound. Use the same prior independently \(O(\log(2m/\delta))\) times and take medians. The stronger confidence dependence in their Appendix A changes priors.

For the lower bound the preceding proof at constant success works for any fixed accuracy below one, since a wrong endpoint sign gives error at least one. It remains to force the confidence term at one question. Use one factor with \(b\) the next even integer above \(\eta\log(1/\delta)\). With \(B=b^2\) copies the probability of hiding an endpoint sign is at least \(2\exp(-(C_*+C)b)\) without any restriction on angles. Thus the average error is at least \(\exp(-(C_*+C)b)>\delta\) for small fixed \(\eta\) and small \(\delta\). Pad by repetitions for any list size. The larger of the list and confidence bounds gives the claimed order. On bounded parameter ranges at least one copy is needed for a fair endpoint sign.

\subsection{How much is one bit worth?}\label{how-much-is-one-bit-worth}

\begin{statementblock}{Theorem}{tradeoff}{Advice and mistakes}

Fix the accuracy in \((0,1)\). With \(h\) mistakes allowed and \(K\) bits of advice, the worst-case copy cost at success probability \(2/3\) is

\[ \Theta\left(\log^2\frac{2m}{h+K+1}\right)
 \quad (h,K\ge0,\ h+K\le m/16).\]

The budgets are integers. The same order holds if we charge only the conditional information in the messages. With no advice and \(0\le h\le m/4\), failure probability \(\delta\in(0,1/3]\) costs \(\Theta(\log^2(2m/((h+1)\delta)))\) copies.

\end{statementblock}

First take no advice. Use the one-question failure guarantee at \(\delta'=(h+1)\delta/m\) for each question on the \textbf{same} labels. Markov\textquotesingle s inequality bounds the chance of more than \(h\) errors. Conversely repeat each of \(\lfloor m/(2h+1)\rfloor\) questions \(2h+1\) times, pad the list and take medians within groups. Success implies accuracy on every original question.

This gives the upper bound also when \(K\le h\). For \(K>h\) the adviser can repair a sparse list of errors. Aim for marginal failure probability \(p=(K/m)^2/C_0\) using the same labels. With probability at least \(2/3\) at most \(s=\lfloor3mp\rfloor\) answers are wrong. Knowing the input and predictions, the adviser sends their locations and replacements from a fixed grid of \(q\) values covering \([-1,1]\) to the required accuracy. Send the empty correction on overflow. For \(s>0\) the bit count before rounding is

\[ \log_2\sum_{j=0}^s \binom{m}{j}q^j
 \le s\log_2(emq/s)
 \le \frac{3K^2}{C_0m}\log_2\frac{eq C_0m^2}{3K^2}\le K.\]

The last step holds uniformly for large enough \(C_0\) depending only on the grid, since \(x\log(1/x)\) is bounded on \((0,1]\). For \(s=0\) no message is needed. The copies cost only order \(\log^2(2m/K)\).

For the converse put \(M=m/(h+K+1)\). In the erasure argument take \(b\) the least even integer above \(\eta\log M\). For sufficiently small fixed \(\eta\) and large \(M\), the mean number of wrong signs in the binomial comparison under \(Q\) satisfies

\[ \mu=mw/2\ge m\exp(-(C_*+C\gamma)b)\ge c m/\sqrt M.\]

Thus \(\mu\ge32(h+K+1)\) once \(M\) is large enough. At budget \(\lfloor\gamma b^2\rfloor\) the binomial bound gives \(Q(E)\le e^{-\mu/8}\) and hence \(P(E)\le 8(\log 2)(K+1)/\mu<2/3\) even for information advice. For bounded \(M\) it suffices to exclude zero copies. Encode \(m\) independent fair signs in orthogonal states with diagonal queries. Without informative messages a fixed prediction makes at least as many errors in stochastic order as a fair binomial variable. For \(m\ge16\) Hoeffding gives \(Q(E)\le e^{-2m(7/16)^2}\), so the same information bound and \(K\le m/16\) exclude success \(2/3\). For \(m<16\) both budgets vanish and even the first sign is a fair guess.

\textbf{Boundary test.} Changing the prior can change the physical measurement itself, even without a new message. The argument does not cover posterior updates or general shadow tomography.

\section*{AI use declaration}
The author directed the research. OpenAI coding agents developed
the construction and proofs, checked comparisons and drafted the text.
A separate AI reader checked the erasure and
information argument in an earlier version. Another independent AI reader found an error in
the first perturbation argument and subsequently checked its
replacement, including the unrestricted rotations. There
has been no external peer review or formal verification.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}